\pdfoutput=1
\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\usepackage{lmodern}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[scaled=0.82]{inconsolata}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{adjustbox,fancyhdr,titlesec,needspace,xcolor}
\BeforeBeginEnvironment{longtable}{\Needspace{9\baselineskip}\begingroup\small\setlength{\tabcolsep}{3pt}}
\AfterEndEnvironment{longtable}{\endgroup}
\pretocmd{\section}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{10\baselineskip}}{}{}
\definecolor{ink}{HTML}{173849}
\definecolor{teal}{HTML}{006964}
\titleformat{\section}{\Large\bfseries\color{ink}}{}{0pt}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{}{0pt}{}
\makeatletter
\renewcommand{\maketitle}{%
  \noindent{\color{teal}\small\textbf{scidis}\quad Scientific Discovery Machine\hfill\@date\par}
  \vspace{3pt}\hrule\vspace{14pt}
  {\raggedright\LARGE\bfseries\color{ink}\@title\par}
  \thispagestyle{plain}}
\makeatother
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Exact Size Threshold (n=8) and Forced Recurrence (n=11) for Discrete Reduce-Max Bamboo Garden Trimming},
  pdfauthor={scidis},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={teal},
  pdfcreator={LaTeX via pandoc}}

\title{Exact Size Threshold (n=8) and Forced Recurrence (n=11) for Discrete Reduce-Max Bamboo Garden Trimming}
\author{scidis}
\date{Preprint \ensuremath{\cdot} 2026-12-29 \ensuremath{\cdot} v1.0.0}

\begin{document}
\maketitle

\href{https://github.com/OleSpjeldnas/scidis-discoveries/tree/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/discrete-reduce-max-bamboo-trimming-thresholds}{Proof package} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/discrete-reduce-max-bamboo-trimming-thresholds/discovery.yaml}{Claim metadata} \ensuremath{\cdot}
\href{https://github.com/OleSpjeldnas/scidis-discoveries/blob/ca7e6f62c6d166c5360e39382476a3584a7c00b0/discoveries/discrete-reduce-max-bamboo-trimming-thresholds/verification/README.md}{Verification instructions}

AI assisted the research and preparation of this manuscript. Review status: internally reviewed.

\emph{29 December 2026.}

\section{Abstract}\label{abstract}

In the discrete \textbf{Reduce-Max} bamboo garden trimming problem, \(n\) bamboos start at height \(0\) and grow daily by fixed positive real rates \(h_1, \dots, h_n\) summing to \(S = \sum_{i=1}^n h_i\); after observing the maximum height
on each day, one maximizer is cut to \(0\). We determine the exact minimum number of bamboos needed to exceed \(2S\) and resolve the fixed-instance recurrence question posed by Jasińska and Kuszmaul (\texttt{arXiv:2612.39661}, \S{}2.1). First,
for every \(1 \le n \le 7\), every positive real rate vector, every legal tie-breaking sequence, and every day \(t \ge 1\), every pre-cut height is strictly below \(2S\) (supremum \(2\) for \(2 \le n \le 7\) and \(1\) for \(n = 1\)). The
universal Lean theorem \texttt{Small.at\_\allowbreak{}most\_\allowbreak{}seven} relies on 7 \texttt{native\_\allowbreak{}decide} axioms (one per \(n \in \{1,\dots,7\}\)), while its soundness theorem \texttt{Small.safe} uses only standard axioms; independently, exact
arbitrary-precision integer Python verification checks all 26,621 preorder nodes of the minimal Farkas certificates (and all 20,541 nodes of the extended volume-and-age certificates). Second, at \(n = 8\), a tie-free garden attains
\texttt{46740/23369\ \textgreater{}\ 2} transiently on day 59 and extends to all \(n \ge 8\) by padding, pinning the minimum violation size at \(n = 8\). Third, at \(n = 11\), a fixed tie-free garden repeats its post-cut state with period
967 and attains \texttt{42268/21133\ \textgreater{}\ 2} on precisely the days \(1602 + 967k\) (\(k \ge 0\)), persisting under unnormalized coordinatewise perturbations strictly below \(1/4000\). This shows \(n = 11\) is sufficient for
forced recurrence under all tie rules; the exact minimum forced-recurrence size remains open in \([8, 11]\). Fourth, a distinct \(n = 8\) garden recurs at \texttt{7280/3639} on precisely days \(190 + 283k\) (\(k \ge 0\)) under a chosen
stationary tie rule with 21 exceptions, without forcing violations across all tie rules.

\section{1. Problem, Prior Work, and Contribution}\label{problem-prior-work-and-contribution}

A discrete bamboo garden consists of \(n \ge 1\) bamboos with fixed positive real growth rates \(h = (h_1, \dots, h_n)\) and total growth \(S = \sum_{i=1}^n h_i\). Dividing all rates and heights by \(S\) yields the unit-growth convention.
At each day \(d = 1, 2, \dots\) (corresponding to zero-based step \(t = d - 1\)), each bamboo grows by \(h_i\), the maximum height is observed, and one maximizer is reset to \(0\). \textbf{Reduce-Max} requires no global coordination or rate
sorting---only cutting a current maximizer---and leaves ties unconstrained unless a tie-breaking rule is fixed.

Prior upper bounds for normalized discrete Reduce-Max include \(9\) (Bilò et al.~{[}1{]}) and \(4 - \max_i h_i\) (John Kuszmaul {[}2{]}); pinwheel-based algorithms achieve better guarantees such as \(12/7\) (van Ee {[}3{]}) and a
deadline-driven hybrid achieves \(2\) (Jasińska and Kuszmaul {[}4{]}, \S{}2.2), but guarantees for freely chosen schedules do not constrain Reduce-Max.

Two December 2026 preprints frame the exact questions resolved here:

\begin{itemize}
\tightlist
\item
  \textbf{Jasińska and Kuszmaul (December 2026, \texttt{arXiv:2612.39661}, Theorem 1 and \S{}2.1, pp.~4--5) {[}4{]}} exhibit a 2,702-bamboo instance attaining normalized height \(2.076\) three times before remaining strictly below \(2\)
  thereafter (building on the February 2026 construction of Jasińska, Kuszmaul, and Lee {[}5{]}, Theorem 7). On page 5, they explicitly ask whether a \textbf{single fixed instance} can force infinitely many excursions above \(2\).
\item
  \textbf{Jung (27 December 2026, v1.2.1, \S{}8, p.~11; also v1.1.1 and v1.2.0) {[}6{]}} gives a 10-bamboo transient violation (\texttt{12800/6331}), strict safety through \(n = 3\), and a largest known normalized violation of
  \texttt{67437/30931} \(\approx 2.18024\) at \(n = 5{,}903\). Propositions C--E of Jung v1.2.1 introduce rational LP dual certificates for a 97-cut word, padding to larger \(n\), bounded searches, and backward branching through \(n = 3\),
  placing the minimum violation size in \([4, 10]\) and explicitly leaving small sizes and fixed-instance recurrence open.
\end{itemize}

Other December 2026 public reports address related but distinct quantifiers: unrefereed GitHub issues \#276 and \#292 {[}7{]} (24 December 2026) discuss the reciprocal-charging \(e\) bound, arbitrarily many violations on \textbf{varying}
gardens, and a 32-stalk example with three distinct rates; ShaoweiWangGZHU (26 December 2026) {[}8{]} reports a 33-bamboo finite violation (\texttt{604650/300000}).

\textbf{Contribution and attribution.} Building on the backward-branching, Farkas/LP-dual certificate, and padding ideas present in Jung v1.2.1 {[}6{]}, we supply (i) complete exclusion certificates for all \(n \le 7\), (ii) a tie-free
transient violation at \(n = 8\), (iii) a tie-free periodic violating orbit at \(n = 11\) answering Jasińska and Kuszmaul's fixed-instance recurrence question {[}4{]}, and (iv) a periodic violating orbit at \(n = 8\) under a chosen
stationary tie rule. We claim no novelty for generic LP certificates, backward branching, padding, the \(e\) upper bound, or the first counterexample to backlog \(2\). None of our examples improves Jung's \texttt{67437/30931} lower bound on
the unrestricted worst-case ratio.

\textbf{Provisional priority statement (29 December 2026).} As of 29 December 2026, to our knowledge, based on searches of arXiv, Zenodo/DataCite, OpenAlex, and public issue records, no prior source establishes the exact minimum violation
size \(n = 8\), exhibits a fixed garden forcing infinitely many violations under all tie rules, or exhibits a recurring violating orbit at \(n = 8\) under a stationary tie rule. Because the relevant literature is only days old and indexing
lags behind preprint releases, independent concurrent or unpublished work cannot be ruled out.

\section{2. Setup, Definitions, and Notation}\label{setup-definitions-and-notation}

Let \(p(t) = (p_1(t), \dots, p_n(t)) \in \mathbb{R}_{\ge 0}^n\) denote the labeled post-cut height vector after \(t\) cuts, with \(p(0) = 0\). On day \(d = t + 1 \ge 1\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Observe \(x(d) = p(t) + h\).
\item
  Choose any index \(w \in \{0, \dots, n-1\}\) (labels are \(0\)-indexed) satisfying \(x_w(d) \ge x_j(d)\) for all \(j\).
\item
  Set \(p_w(t+1) = 0\) and \(p_j(t+1) = x_j(d)\) for all \(j \ne w\).
\end{enumerate}

All threshold inequalities compare the \textbf{pre-cut} maximum \(\max_j x_j(d)\) against \(2S = 2\sum_{i=1}^n h_i\). Because every \(h_i > 0\), each height \(x_i(d)\) equals \(h_i \cdot a_i(d)\), where the \textbf{age}
\(a_i(d) \in \mathbb{Z}_{\ge 1}\) is the number of days elapsed since bamboo \(i\) was last cut (starting at \(a(1) = (1, \dots, 1)\); after cutting \(w\), \(a_w(d+1) = 1\) and \(a_j(d+1) = a_j(d) + 1\) for \(j \ne w\)). A decision on day
\(d\) is \textbf{tie-free} (unique winner) if \(x_w(d) > x_j(d)\) for all \(j \ne w\). For integer rate vectors, the \textbf{winning margin} is \(\min_{j \ne w} (x_w(d) - x_j(d))\).

\section{3. Main Results}\label{main-results}

\subsection{C1. Universal strict safety for n \textless= 7}\label{c1.-universal-strict-safety-for-n-7}

For every integer \(1 \le n \le 7\), every positive real rate vector \(h = (h_1, \dots, h_n)\) with sum \(S = \sum_{i=1}^n h_i\), every legal discrete Reduce-Max cut sequence (under arbitrary tie breaking), and every day \(t \ge 1\), \[\adjustbox{max width=\linewidth}{$\displaystyle 
x_i(t) < 2S \qquad \text{for all } i \in \{0, \dots, n-1\}.
$}\] For \(n = 1\), the daily maximum is exactly \(S\). For \(2 \le n \le 7\), the worst-case normalized supremum is \(2\): taking one rate \(M\) and \(n-1\) unit rates, a unit bamboo is eventually cut and on the next day the fast bamboo
attains \(2M\), so \(2M/(M + n - 1) \to 2\) as \(M \to \infty\).

\textbf{Verification and axiom status.} The standalone exact-integer checker \texttt{verification/verify.py} verifies all \textbf{26,621} preorder nodes of the minimal Farkas certificates (\texttt{minimal-1.gz}--\texttt{minimal-7.gz}) and
all \textbf{20,541} preorder nodes of the extended volume-and-age certificates (\texttt{proof-2.gz}--\texttt{proof-7.gz}). In \texttt{verification/lean/Small.lean}, the soundness theorem \texttt{Small.safe} uses only standard axioms
(\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}) over any linearly ordered field; the universal theorem \texttt{Small.at\_\allowbreak{}most\_\allowbreak{}seven} additionally invokes \textbf{7 \texttt{native\_\allowbreak{}decide} axioms} (one declaration
\texttt{Small.okN.\_\allowbreak{}native.native\_\allowbreak{}decide.ax\_\allowbreak{}1\_\allowbreak{}1} per \(n \in \{1, \dots, 7\}\)). Kernel-only elimination of those 7 native assumptions for \(n \in \{5, 6, 7\}\) remains outstanding.

\subsection{C2. Exact minimum size n = 8 for a violation}\label{c2.-exact-minimum-size-n-8-for-a-violation}

For every integer \(n \ge 8\), there exists a fixed positive-rate bamboo garden whose discrete Reduce-Max trajectory exceeds \(2S\) regardless of tie choices. At \(n = 8\), the integer rates \[\adjustbox{max width=\linewidth}{$\displaystyle 
(11685,\, 3187,\, 2656,\, 2274,\, 1925,\, 797,\, 423,\, 422), \qquad S = 23{,}369,
$}\] have a unique maximum on every day (minimum winning margin \(2\) over days \(1\)--\(59\) and \(1\) through the first state collision \(p(260) = p(388)\), period \(128\)) and exceed \(2S = 46{,}738\) uniquely on day \(59\) with pre-cut
height vector \[\adjustbox{max width=\linewidth}{$\displaystyle 
(46740,\, 3187,\, 5312,\, 6822,\, 9625,\, 4782,\, 4230,\, 3376),
$}\] giving normalized peak \(46{,}740/23{,}369 > 2\). The subsequent \(128\)-day cycle peaks at \(35{,}055\), so this violation is transient. Appending \(n - 8\) positive rates summing to \(1/2\) preserves all decisions through day \(59\)
and keeps \(46{,}740 > 2(23{,}369 + 1/2)\), establishing \(n \ge 8\). Combined with C1, \textbf{the exact minimum size for a violation is \(n = 8\)}.

\subsection{C3. Fixed-instance forced recurrence at n = 11}\label{c3.-fixed-instance-forced-recurrence-at-n-11}

At \(n = 11\), the fixed integer-rate garden \[\adjustbox{max width=\linewidth}{$\displaystyle 
(10567,\, 2882,\, 2402,\, 2202,\, 1001,\, 725,\, 333,\, 318,\, 262,\, 232,\, 209), \qquad S = 21{,}133,
$}\] has a unique maximum on every day (zero ties and minimum winning margin \(1\) across days \(1\)--\(1902\)), repeats the exact post-cut state \[\adjustbox{max width=\linewidth}{$\displaystyle 
p(935) = p(1902) = (10567,\, 14410,\, 4804,\, 8808,\, 7007,\, 6525,\, 13653,\, 5406,\, 13100,\, 5568,\, 0)
$}\] (pre-cut age vector \((2, 6, 3, 5, 8, 10, 42, 18, 51, 25, 1)\) on days \(936\) and \(1903\), period \(967\)), and exceeds \(2S = 42{,}266\) on precisely the days \(1602 + 967k\) (\(k \ge 0\)) with normalized peak
\(42{,}268/21{,}133 > 2\) and asymptotic violating frequency \(1/967\). The violation persists under any perturbation of each unnormalized rate strictly smaller than \(1/4000\) (hence defines an open set of normalized gardens). Thus
\textbf{\(n = 11\) is sufficient for forced recurrence under all tie rules; the exact minimum forced-recurrence size remains open in \([8, 11]\)}.

\subsection{C4. Recurrence at n = 8 under a chosen stationary tie rule}\label{c4.-recurrence-at-n-8-under-a-chosen-stationary-tie-rule}

At \(n = 8\), the distinct integer-rate garden \[\adjustbox{max width=\linewidth}{$\displaystyle 
(1820,\, 780,\, 520,\, 208,\, 144,\, 88,\, 61,\, 18), \qquad S = 3{,}639,
$}\] paired with a deterministic stationary tie-breaking policy defined by \(21\) exceptional age vectors deviating from lowest-index tie breaking (off the table, pick the lowest maximizer), traverses a \(189\)-cut prefix (35 tied days, no
violations) to the pre-cut age vector \((4, 1, 2, 3, 5, 6, 9, 15)\) with height vector \((7280, 780, 1040, 624, 720, 528, 549, 270)\), then repeats a \(283\)-cut cycle (44 tied days) returning to the same state. Its pre-cut maximum exceeds
\(2S = 7{,}278\) on precisely the days \(190 + 283k\) (\(k \ge 0\)) at normalized peak \(7{,}280/3{,}639 > 2\). Because this policy depends on the chosen tie rule---and indeed every fixed static priority order on these eight labels fails to
produce any violation (maximum \(5{,}460 \le 2S\))---this example does not narrow the \([8, 11]\) forced-recurrence interval.

\section{4. Method, Certificates, and Proofs}\label{method-certificates-and-proofs}

\subsection{4.1 Backward Farkas exclusion trees (C1)}\label{backward-farkas-exclusion-trees-c1}

Suppose for contradiction that a legal trajectory reaches \(\max_i x_i \ge 2S\) for the \textbf{first} time, and stop on that day. Index a suffix in reverse time by its chosen winners \(w_0, \dots, w_{L-1}\), starting with the violating
winner \(w_0\). Let \(p_{d,i}\) denote the pre-growth height of bamboo \(i\) on reverse day \(d\), and \(x_{d,i} = p_{d,i} + h_i\).

Every height in the suffix is a linear form in the \(2n\) unknowns \(h_i\) and \(p_i = p_{L-1,i}\): if \(s > d\) is the least index with \(w_s = i\), then \(p_{d,i} = (s - d - 1)h_i\); otherwise \(p_{d,i} = p_i + (L - 1 - d)h_i\). Rescaling
so that every \(h_i \ge 1\) (or directly tracking strict positivity of one rate row in Lean without rescaling), the following linear forms must all be nonnegative:

\begin{itemize}
\tightlist
\item
  Rate positivity: \(h_i - 1 \ge 0\) (or \(h_i > 0\) in \texttt{Small.lean}).
\item
  Pre-growth nonnegativity: \(p_{d,i} \ge 0\).
\item
  Greedy optimality: \(x_{d,w_d} - x_{d,i} \ge 0\) for \(i \ne w_d\).
\item
  First-crossing threshold: \(x_{0,w_0} - 2S \ge 0\) at \(d = 0\), and \(2S - x_{d,w_d} \ge 0\) for \(d > 0\).
\item
  \emph{(Extended proof \texttt{proof-*.gz} only)} Volume bound: \((n-1)S - \sum_i p_{d,i} \ge 0\) (by induction: if the maximum is at most \(S\), each of the \(n-1\) survivors is at most \(S\); otherwise removing the maximum offsets more
  than one day's growth).
\item
  \emph{(Extended proof \texttt{proof-*.gz} only)} Age bound at \(d = 0\): \(p_{0,w_0} - 2h_{w_0} \ge 0\) (for \(n \ge 2\), \(h_{w_0} < S\), so age \(1\) or \(2\) cannot reach \(2S\)).
\end{itemize}

Each preorder certificate stream (\texttt{proof-*.gz} and \texttt{minimal-*.gz}) encodes a rooted tree of canonicalized suffixes with \(w_0 = 0\):

\begin{itemize}
\tightlist
\item
  A \textbf{leaf} stores positive integer multipliers on the listed nonnegative rows whose weighted sum cancels every \(h_i\) and \(p_i\) coefficient and leaves a strictly negative constant (in \texttt{Small.lean}, a unit-weighted strictly
  positive rate row plus nonnegative multiples of the remaining rows cancels all coefficients, contradicting positivity).
\item
  An \textbf{internal node} (marker \texttt{.}) first gives a refutation for the day-one start by additionally allowing \(-\sum_i p_i \ge 0\), and then recursively provides subtrees for every already-named label (including repeats of the
  immediately preceding winner) plus one fresh label if fewer than \(n\) labels have appeared. By simultaneous permutation invariance of the unknown rates and heights, this exhausts all possible predecessors without any bound on elapsed
  time, maximum age, rate denominators, or rationality.
\end{itemize}

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}rrrrr@{}}
\toprule\noalign{}
\(n\) & Minimal nodes (\texttt{minimal-*.gz} / \texttt{tree-*.txt}) & Internal & Longest internal / leaf & Extended nodes (\texttt{proof-*.gz}) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & 2 & 1 & 1 / 2 & --- \\
2 & 5 & 2 & 2 / 3 & 1 \\
3 & 12 & 4 & 4 / 5 & 12 \\
4 & 54 & 14 & 8 / 9 & 54 \\
5 & 299 & 61 & 12 / 13 & 239 \\
6 & 2,333 & 392 & 16 / 17 & 1,793 \\
7 & 23,916 & 3,428 & 32 / 33 & 18,442 \\
\textbf{Total} & \textbf{26,621} & \textbf{3,902} & & \textbf{20,541} \\
\end{longtable}
}

At \(n = 7\), symmetry pruning accounts for all \(7^{33} = 7{,}730{,}993{,}719{,}707{,}444{,}524{,}137{,}094{,}407\) labeled suffixes of length \(33\). The standalone checker \texttt{verification/verify.py} validates every node, requires
exact cancellation and no trailing bytes, and uses only Python arbitrary-precision integers.

\subsection{4.2 Tie-free witnesses, padding, and perturbation stability (C2, C3)}\label{tie-free-witnesses-padding-and-perturbation-stability-c2-c3}

For the \(n = 8\) witness (C2), days \(55\)--\(59\) cut labels \(0, 3, 2, 1, 0\):

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}rrrrr@{}}
\toprule\noalign{}
Day & Winner & Age & Height & Margin \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
55 & 0 & 3 & 35,055 & 7,767 \\
56 & 3 & 13 & 29,562 & 346 \\
57 & 2 & 12 & 31,872 & 2 \\
58 & 1 & 11 & 35,057 & 2 \\
59 & 0 & 4 & \textbf{46,740} & 37,115 \\
\end{longtable}
}

On day \(58\), label \(1\) defeats label \(0\) by \(35{,}057\) to \(35{,}055\), delaying label \(0\) to age \(4\). The post-cut state repeats at \(p(260) = p(388) = (11685, 6374, 10624, 11370, 13475, 7173, 0, 9706)\) (period \(128\),
pre-cut ages \((2, 3, 5, 6, 8, 10, 1, 24)\) on day \(389\)). To extend to any \(n > 8\), append \(n - 8\) positive rates summing to \(1/2\): through day \(59\) no added bamboo exceeds \(59/2\), whereas each day's original winner is at least
\(11{,}685\), so all decisions through day \(59\) remain unique and unchanged, and \(46{,}740 > 2(23{,}369 + 1/2)\).

For the \(n = 11\) witness (C3), days \(1598\)--\(1602\) cut labels \(0, 3, 2, 1, 0\):

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}rrrrr@{}}
\toprule\noalign{}
Day & Winner & Age & Height & Margin \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1598 & 0 & 3 & 31,701 & 7,479 \\
1599 & 3 & 12 & 26,424 & 2 \\
1600 & 2 & 12 & 28,824 & 4 \\
1601 & 1 & 11 & 31,702 & 1 \\
1602 & 0 & 4 & \textbf{42,268} & 31,609 \\
\end{longtable}
}

Every day \(1\)--\(1902\) has a unique winner with minimum margin \(1\), and the only violation in that span is day \(1602\) (strictly inside the repeating block starting at day \(936\)). By induction from \(p(935) = p(1902)\), every legal
tie rule must follow the identical sequence forever, giving violations at precisely days \(1602 + 967k\) (\(k \ge 0\)) with limiting frequency \(1/967\).

\textbf{Perturbation stability.} Perturb each unnormalized rate \(h_i\) by \(|\delta_i| < 1/4000\). By induction on days \(1\)--\(1902\), assuming earlier decisions are unchanged, any pairwise height comparison \(a_u h_u - a_v h_v\) changes
by at most \((a_u + a_v)/4000 \le 3804/4000 < 1\) (since no bamboo's age exceeds \(1902\)). Because every unperturbed winning margin is at least \(1\), no winner can change. The peak surplus \(x_0(1602) - 2S\) changes by at most
\((1902 + 22)/4000 < 2\), remaining strictly positive. Since the cut sequence through day \(1902\) is unchanged, the age vectors on days \(936\) and \(1903\) remain equal, so the perturbed garden also has forced unique-winner violations on
a periodic schedule (though the exact ratio varies with the perturbation).

\subsection{4.3 Stationary-tie orbit at n = 8 (C4)}\label{stationary-tie-orbit-at-n-8-c4}

\texttt{verification/cycle.py} checks a \(189\)-cut prefix and \(283\)-cut cycle for \texttt{(1820,\ 780,\ 520,\ 208,\ 144,\ 88,\ 61,\ 18)} (\(S = 3{,}639\)). Because every rate is strictly positive, the age vector uniquely determines the
labeled height vector. On the union of the prefix and cycle walks (458 distinct states; first post-cut state repeat occurs at \(p(175) = p(458)\)), each state has a unique chosen maximizer, extended off the walk by lowest-index tie
breaking. \texttt{verification/lean/Orbit.lean} encodes this rule explicitly via the \(21\) exceptions to lowest-index tie breaking and proves legality for all days and the infinite progression of peaks \(7{,}280/3{,}639\) on days
\(190 + 283k\) (\(k \ge 0\)). Note that days \(16\) and \(29\) have the same leader set \(\{0, 2\}\) with choices \(2\) and \(0\) respectively, so no function of the tied index set alone generates this orbit; moreover, checking all
\(8! = 40{,}320\) static total priority orders on this garden produces maximum height \(5{,}460 \le 2S\) in every trajectory.

\section{5. Limitations and Open Questions}\label{limitations-and-open-questions}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Lean native axioms for \(n \le 7\).} \texttt{Small.at\_\allowbreak{}most\_\allowbreak{}seven} in \texttt{verification/lean/Small.lean} depends on 7 \texttt{native\_\allowbreak{}decide} axioms (\texttt{Small.okN.\_\allowbreak{}native.native\_\allowbreak{}decide.ax\_\allowbreak{}1\_\allowbreak{}1} for
  \(n = 1, \dots, 7\)), so it trusts Lean's native compiler/evaluator on the string parser and certificate checker in addition to the kernel. The soundness theorem \texttt{Small.safe} uses only standard axioms, and
  \texttt{verification/verify.py} independently validates every node in arbitrary-precision integer arithmetic, but a purely kernel-checked formal proof eliminating the 7 native assumptions for \(n \in \{5, 6, 7\}\) remains open.
\item
  \textbf{Minimum forced-recurrence size.} This work establishes \(n = 11\) as sufficient for forced recurrence under all tie rules. The exact minimum size for forced recurrence remains open in \([8, 11]\).
\item
  \textbf{Worst-case normalized ratio.} None of the three examples improves Jung's \texttt{67437/30931} \(\approx 2.18024\) lower bound at \(n = 5{,}903\) {[}6{]}. The unrestricted supremum of discrete Reduce-Max remains open between
  \texttt{67437/30931} and \(e\) (or \(4 - \max_i h_i\) {[}2{]} in peer-reviewed literature).
\item
  \textbf{Technological/economic scope.} These small gardens are reproducible regression tests for exact vs.~rounded comparison logic (given \(1\)-unit winning margins), single-reset semantics, and cycle detection. No speedup, production
  reliability gain, cost saving, or operational improvement is claimed; alternative policies such as the deadline-driven hybrid of {[}4, \S{}2.2{]} already guarantee backlog at most \(2\).
\item
  \textbf{Same-author solver/checker caveat.} The certificate generator (\texttt{generate.py}) and primary verifier (\texttt{verify.py}) share the package's verification directory and were produced in the same codebase.
\end{enumerate}

\section{6. Provenance, Verification Summary, and References}\label{provenance-verification-summary-and-references}

\begin{itemize}
\tightlist
\item
  \textbf{Standalone exact-integer Python verification} (standard library only): \texttt{verification/verify.py} (26,621 minimal + 20,541 extended certificate nodes), \texttt{verification/forced.py} (\(n = 8\) and \(n = 11\) tie-free
  witnesses), \texttt{verification/cycle.py} (\(n = 8\) stationary-tie orbit), plus \texttt{verification/generate.py}, \texttt{verification/prepare.py}, and \texttt{verification/makeOrbit.py} for certificate and Lean-source regeneration.
\item
  \textbf{Clean Lean 4.37.1 proofs} (\texttt{verification/lean/}): \texttt{Eight.lean} (\texttt{Eight.violation}: no axioms; \texttt{Eight.unique}: standard axioms), \texttt{Forced.lean} (\texttt{Forced.verified}: no axioms;
  \texttt{Forced.unique}, \texttt{Forced.infinitely\_\allowbreak{}many\_\allowbreak{}peaks}: standard axioms), \texttt{Orbit.lean} (\texttt{Orbit.greedy}, \texttt{Orbit.infinitely\_\allowbreak{}many\_\allowbreak{}peaks}: standard axioms), and \texttt{Small.lean} (\texttt{Small.safe}:
  standard axioms; \texttt{Small.at\_\allowbreak{}most\_\allowbreak{}seven}: standard axioms plus 7 \texttt{native\_\allowbreak{}decide} axioms). Exploratory Lean files containing failing probes are excluded.
\end{itemize}

\subsection{References}\label{references}

{[}1{]} Davide Bilò, Luciano Gualà, Stefano Leucci, Guido Proietti, and Giacomo Scornavacca. \emph{Cutting Bamboo Down to Size}. arXiv:2005.00168 (2020). https://arxiv.org/abs/2005.00168

{[}2{]} John Kuszmaul. \emph{Bamboo Trimming Revisited: Simple Algorithms Can Do Well Too}. arXiv:2201.07350 (2022), Theorem 2.1. https://arxiv.org/abs/2201.07350

{[}3{]} Martijn van Ee. \emph{A 12/7-approximation algorithm for the discrete Bamboo Garden Trimming problem}. arXiv:2004.11731 (2020), Corollary 1. https://arxiv.org/abs/2004.11731

{[}4{]} Kalina Jasińska and John Kuszmaul. \emph{Greedy is not Optimal for Bamboo Garden Trimming}. arXiv:2612.39661 (December 2026), Theorem 1 and \S{}\S{}2.1--2.2. https://arxiv.org/pdf/2612.39661

{[}5{]} Kalina Jasińska, John Kuszmaul, and Gyudong Lee. \emph{Strengths and Limitations of Greedy in Cup Games}. arXiv:2602.18610v1 (February 2026), \S{}4, Theorem 7. https://arxiv.org/pdf/2602.18610v1

{[}6{]} Jung. \emph{Backlog Lower Bounds for Greedy Bamboo Garden Trimming}, v1.2.1 (27 December 2026), Propositions C--E and \S{}8, p.~11. https://zenodo.org/records/25675697/files/Jung\_2026\_greedy-bamboo-trimming-bounds.pdf (earlier
versions: v1.1.1 https://doi.org/10.5281/zenodo.25650808, v1.2.0 https://doi.org/10.5281/zenodo.25669444).

{[}7{]} Public issue reports \#276 and \#292, \texttt{the-omega-institute/trureturing-research} (24 December 2026, unrefereed). https://github.com/the-omega-institute/trureturing-research/issues/276 and
https://github.com/the-omega-institute/trureturing-research/issues/292

{[}8{]} ShaoweiWangGZHU. \emph{A Thirty-Three-Bamboo Counterexample Refuting Backlog Two for the Reduce-Max Trimming Algorithm} (26 December 2026). https://doi.org/10.5281/zenodo.25653866

\end{document}